\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Twenty-vertex configurations on pentagons and domino tilings},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Ice}{Ice}
\DeclareMathOperator{\Til}{Til}

\title{Twenty-vertex configurations on pentagons and domino tilings}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the twenty-vertex model with extended domain wall boundary
conditions of the third type on the pentagon $P_{n,k}$ has as many configurations
as the extended triangle $T_{n,k}$ has domino tilings, for all $n$ and $k$. This
was conjectured by Di Francesco and Guitter, and Di Francesco proved it for the
three largest domains, $k=n-1$, $n-2$ and $n-3$. The number of configurations is
therefore an explicit determinant of size $n$ at every truncation of the domain.
The proof writes both counts as values of one coefficient functional and compares
them through an identity for alternating sums that holds for an arbitrary linear
functional on a quadratic algebra. The equality of the two counts is checked in Lean, with
the tilings described by nonintersecting Schr\"oder paths.

This work has not yet been reviewed by experts. The proofs, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under
the author's direction.
\end{abstract}
\medskip


\section{Introduction}

The twenty-vertex model counts orientations of a piece of the triangular lattice with
three edges entering and three edges leaving each vertex. On the pentagon $P_{n,k}$ of Di
Francesco and Guitter, these configurations are now counted by an $n\times n$ determinant of
path numbers for every $n$ and $k$, that is, wherever the domain is cut off.

We use their description by osculating paths \cite{DFG}. Take $n$ columns and
$n+k$ rows, numbered from the top. A configuration is a set of occupied edges, each directed
east, south or southeast, such that every vertex has as many occupied incoming as
outgoing edges. On the boundary, the first $n$ west edges and all $n$ south edges are occupied and
all other edges are empty. Let $\Ice(n,k)$ be the number of configurations. For $k=0$ this is the
model on a square with the boundary conditions called DWBC3.

The extended triangle $T_{n,k}$, for $0\le k\le n$, is defined in \cite{DFG} through
the paths that encode its domino tilings. Let $\Til(n,k)$ be the number of families of $n$
nonintersecting Schr\"oder paths, with steps $(1,1)$, $(1,-1)$ and $(2,0)$, the $i$th from
$(0,2i)$ to $(2i+1,2i+1)$ for $0\le i<n$, at heights between $0$ and $2n-1+k$.

\begin{proposition}[{Di Francesco and Guitter \cite[Section~6.3.2]{DFG}}]\label{prop:source}
For $0\le k\le n$ the number of domino tilings of $T_{n,k}$ is $\Til(n,k)$.
\end{proposition}

Di Francesco and Guitter \cite[Conjecture~11]{DFG} write: ``We conjecture that the number of
configurations of the 20V model with extended DWBC3 boundary conditions on a pentagon $P_{n,k}$ is
equal to the number of domino tilings of the extended triangle $T_{n,k}$ for all $n$, $k$.''
The case $k=0$ is their Conjecture~10. They checked $n\le6$. Di Francesco stated both conjectures again in 2022 \cite[Conjectures~3 and~4]{DFO}.

\begin{theorem}\label{thm:main}
For all integers $n\ge1$ and $k\ge0$,
\[
 \Ice(n,k)=\Til(n,k).
\]
\end{theorem}

With Proposition~\ref{prop:source} this proves the conjecture. By the Lindstr\"om--Gessel--Viennot lemma, as in \cite{DFG}, Theorem~\ref{thm:main} also gives
$\Ice(n,k)=\det(S_{ij})_{i,j=0}^{n-1}$, where $S_{ij}$ is the number of Schr\"oder paths from $(0,2i)$ to $(2j+1,2j+1)$ at heights between $0$ and $2n-1+k$.

Di Francesco \cite{DF} proved the case $k=n-1$ by comparing two determinants, and
the cases $k=n-2$ and $k=n-3$ by recursion relations that involve the first case and its refinements.
For $k=n-1$ the common number has a product formula, conjectured in \cite{DF} and proved in \cite{KKS}, \cite{CHK} and \cite{BC}.
Corteel, Huang and Krattenthaler \cite{CHK} noted that the remaining
cases of the conjecture were open. Here the lower boundary is kept throughout, so all cuts are treated
at once.

Both counts turn out to be values of the same functional. Let
\[
 \mathcal A=\mathbb Q[[s]][X]\big/\bigl(X^2-(1-4s+s^2)X+s^2\bigr),
\]
and let $\varphi\colon\mathcal A\to\mathbb Q[[s]]$ be any $\mathbb Q[[s]]$-linear map. Give the $n$ factors of
$\mathcal A^{\otimes n}$, the tensor product over $\mathbb Q$, their own variables $s_i,X_i$, and let $L_\varphi$ be the linear form on $\mathcal A^{\otimes n}$ with
\begin{equation}\label{eq:L}
 L_\varphi(g_1\otimes\cdots\otimes g_n)=\det\bigl([s^{i-1}]\varphi(g_j)\bigr)_{i,j=1}^n .
\end{equation}

\begin{theorem}\label{thm:alt}
For every $n\ge1$ and every $\mathbb Q[[s]]$-linear $\varphi\colon\mathcal A\to\mathbb Q[[s]]$,
\[
 L_\varphi\Bigl(\prod_{1\le i<j\le n}(X_i+s_is_j)\Bigr)
 =\det\Bigl([s^{i-1}]\,\varphi\bigl(X^{n-j}(1-s^{2j})\bigr)\Bigr)_{i,j=1}^n .
\]
\end{theorem}

For one choice of $\varphi$ the left side is $\Ice(n,k)$ and the right side is $\Til(n,k)$.
Theorem~\ref{thm:alt} is the hard step. It is proved in Section~\ref{sec:alt}.

\section{The column formula}\label{sec:ice}

Let $x$ and $t$ be the roots in $\mathbb Q[[s]]$ of $Z^2-(1-s)Z+s$ with $x(0)=1$ and
$t(0)=0$. For either root $z$ the other is $w(z)=(1-z)/(1+z)$, and $s=z\,w(z)$. Their squares are
the roots of the polynomial defining $\mathcal A$. For $k\ge0$ let
\begin{equation}\label{eq:phik}
 \varphi_k(g)=x^{k+1}g(x^2)-t^{k+1}g(t^2).
\end{equation}

\begin{lemma}\label{lem:ice}
Let $x$ and $t$ be the roots in $\mathbb Q[[s]]$ of $Z^2-(1-s)Z+s$ with $x(0)=1$ and $t(0)=0$, and let $\varphi_k$ be the map
\eqref{eq:phik}. For all $n\ge1$ and $k\ge0$, $\Ice(n,k)=L_{\varphi_k}\bigl(\prod_{i<j}(X_i+s_is_j)\bigr)$.
\end{lemma}

\begin{proof}
Let $H=n+k$. Consider the last $r$ columns, with $r$ occupied edges arriving from the
west in rows $y_1\le\dots\le y_r$, at most two in a row, and the same boundary conditions
elsewhere. Put $d_i=H-y_i$ and let $G_r(d)$ be the number of configurations,
with $G_r(d)=0$ when the last arrival is one row below the bottom. Set
\[
 K(a,b)=a+w(a)\,b\,w(b)=\frac{(a+b)(1+a-b+ab)}{(1+a)(1+b)},
\]
and let $\Delta_r$ be the functional \eqref{eq:L}, for functions of $z_1,\dots,z_r$, in which each slot takes the
value at $z_i=x(s_i)$ minus the value at $z_i=t(s_i)$. We show by induction on $r$ that
\begin{equation}\label{eq:G}
 G_r(d)=\Delta_r\Bigl(\prod_i z_i^{d_i+1}\prod_{i<j}K(z_i,z_j)\Bigr).
\end{equation}
For $d_i=H-i$ we have $d_i+1=(k+1)+(n-i)$, and $aK(a,b)=a^2+a\,w(a)\,b\,w(b)$, so
\eqref{eq:G} is the lemma. The case $r=1$ is clear. If $d_r=-1$, the argument
does not depend on the choice of root in the last slot and both sides vanish.

Let $b_1\ge\dots\ge b_{r-1}$ be the deficits at which edges leave the first of the $r$ columns,
before a southeast step changes the row. The vertical edges of that column are the
partial sums of arrivals minus departures, so they are $0$ or $1$ exactly when
$d_i\ge b_i\ge d_{i+1}$ for all $i$. A single departure at deficit $b$ continues east or southeast,
which gives $z^b(1+z)$. Two departures at the same $b$ continue one each way, which gives $(zv)^bz$ for
adjacent slots $z,v$. Now
\[
 2z-(1+z)(1+v)=-(1-z+v+zv),
\]
and $(1-z+v+zv)K(z,v)$ is symmetric in $z,v$, so $\Delta_{r-1}$ does not distinguish $(zv)^bz$ from half of
$(zv)^b(1+z)(1+v)$. We may therefore sum over all $b$ in the intervals, giving weight $-\frac12$ to each
marked pair of equal adjacent departures and summing over sets of disjoint marked pairs. Triples of equal
departures, which are not allowed, get weight $1-\frac22=0$. Four cannot occur, because at most two edges arrive in a row.

An unmarked slot contributes
\[
 \sum_{b=d_{i+1}}^{d_i}z^b(1+z)=\frac{z^{d_{i+1}+1}-z^{d_i+2}}{z\,w(z)},
\]
a low term minus a high term. A mark on slots $i,i+1$, together with the choice of low in slot $i$ and high in
slot $i+1$, contributes
\[
 -\frac{(zv)^{d_{i+1}+1}}{2\,z\,w(z)\,v\,w(v)}\bigl((1-z)(1-v)+2v\bigr),
\]
and $(1-z)(1-v)+2v=1-z+v+zv$, so this vanishes under $\Delta_{r-1}$. Pairing terms by their leftmost
mark or low--high pair cancels everything except $i-1$ highs followed by $r-i$ lows, for $1\le i\le r$, with
sign $(-1)^{i-1}$. This is the expansion of the right side of \eqref{eq:G} along the coefficient of
degree $0$. If slot $i$ takes that coefficient then only $z_i=1$ contributes. Since $K(1,v)=1$ and
$K(z,1)=z$, each earlier slot gains a factor $z$, and the factors $1/(z\,w(z))$ shift the remaining degrees
$1,\dots,r-1$ to $0,\dots,r-2$.
\end{proof}

\section{The tiling determinant}\label{sec:paths}

\begin{lemma}\label{lem:tilings}
Let $x$ and $t$ be the roots in $\mathbb Q[[s]]$ of $Z^2-(1-s)Z+s$ with $x(0)=1$ and $t(0)=0$, and let $\varphi_k$ be the map
\eqref{eq:phik}. For all $n\ge1$ and $k\ge0$,
$\Til(n,k)=\det\bigl([s^{i-1}]\varphi_k(X^{n-j}(1-s^{2j}))\bigr)_{i,j=1}^n$.
\end{lemma}

\begin{proof}
By the Lindstr\"om--Gessel--Viennot lemma, as in \cite{DFG}, $\Til(n,k)$ is the determinant of the numbers
of paths from $(0,2i)$ to $(l,l)$, with $l=2j-1$, that stay below height $M=2n+k$, for $0\le i<n$
and $1\le j\le n$. Heights are never negative on such a path. Let $U_l(v)=[q^l]\,1/(1-(1+v)q-vq^2)$. Marking
down steps and horizontal steps by $v$ shows that there are $[v^i]U_l$ paths without the upper bound. Reflecting in
height $M$ up to the first contact moves the start to height $2(M-i)$, so we subtract $[v^{M-i}]U_l$. This is $[v^i]v^{M-l}U_l$, because $v^lU_l(1/v)=U_l(v)$. So column $j$ holds the first $n$
coefficients of $(1-v^{M-l})U_l(v)$.

Substitute $v=t/x$, a series in $s$ beginning with $s$, and multiply by $(1/x+t)x^{M+1}$, which has constant
term $1$. Both operations are unitriangular on the rows. As $U_l$ is
$(x^{-l-1}-(-t)^{l+1})/(x^{-1}+t)$ and $l$ is odd, column $j$ becomes
\[
 (x^{M-l}-t^{M-l})\bigl(1-(xt)^{l+1}\bigr)=\varphi_k(X^{n-j})(1-s^{2j}). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:alt} to $\varphi=\varphi_k$, with Lemmas~\ref{lem:ice} and~\ref{lem:tilings}.
\end{proof}

\section{The alternating identity}\label{sec:alt}

We replace the $n$-fold zero of $s^n$ by $n$ distinct nodes. There the left side of Theorem~\ref{thm:alt} becomes a
determinant, whose columns span a space that is determined by deleting nodes one at a time. When the nodes come together, that
space becomes the orthogonal complement of the tiling columns for an alternating form, and complementary minors are proportional.

\subsection{Distinct nodes}
Let $\alpha_1,\alpha_2,\dots$ and $\epsilon$ be independent variables, $\mathbb K=\mathbb Q(\alpha_1,\alpha_2,\dots)((\epsilon))$ and
$a_i=\epsilon\alpha_i$. At the node $a=a_i$ let $\mathcal A_a=\mathbb K[X]/(X^2-(1-4a+a^2)X+a^2)$, whose elements we write
$Xp+q$. In $\mathcal A_a$ let $v$ be the element with $vX=a$. For a finite set $T$ of nodes let
$V_T=\bigoplus_{a\in T}\mathcal A_a$, and let $1\in V_T$ be $1$ at each node.

\begin{proposition}\label{prop:nodes}
There are subspaces $G_T\subset V_T$ for all nonempty finite $T$, with $\dim G_T=|T|-1$ and $G_T\cap \mathbb K1=0$, such that the following
hold with $E_T=G_T\oplus \mathbb K1$.
\begin{enumerate}
\item[\textup{(i)}] If $|T|\ge2$ and $a\in T$, then multiplication by $v+a$ after restriction to $T\setminus\{a\}$ maps $G_T$
onto $E_{T\setminus\{a\}}$.
\item[\textup{(ii)}] If $|T|\ge2$, each element of $G_T$ has the form $Xp(a)+q(a)$ at every $a\in T$, for polynomials $p,q$ of degree at most
$|T|-2$ with $q(0)=[s^{|T|-2}]p\cdot\prod_{a\in T}(-a)$.
\item[\textup{(iii)}] For $T=\{a_1,\dots,a_n\}$ there are $g_1,\dots,g_{n-1}\in G_T$ such that, with $g_n=1$ and for all linear forms
$\psi_i$ on $\mathcal A_{a_i}$, the determinant $\det(\psi_i(g_j))_{i,j=1}^n$ equals
\[
 \sum_{\pi\in S_n}\sgn(\pi)\,(\psi_{\pi(1)}\otimes\cdots\otimes\psi_{\pi(n)})\Bigl(\prod_{i<j}(X_i+s_is_j)\Bigr),
\]
where slot $i$ is taken at the node $a_{\pi(i)}$.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:nodes}. The spaces are written down for $|T|\le4$, and
for $|T|\ge5$ condition (i) defines $G_T$, because its restrictions agree on overlaps. In (iii) the
normalizations for different deleted nodes are compatible because
\[
 (v+a)(X+ab)=a+b-4ab+ab^2+a^2b\qquad\text{in }\mathcal A_b
\]
is symmetric in $a$ and $b$.

\subsection{Coalescing}
Let $J_d$ be the $d\times d$ matrix with ones next to the diagonal and zeros elsewhere. Let $M_0$ be empty, and let
$M_d=(4I-J_d-\widehat M_{d-1})^{-1}$, where $\widehat M_{d-1}$ is $M_{d-1}$ with a zero last row and column
added. The inverses exist because these matrices are positive definite (Appendix~\ref{app:limit}). In $\mathcal A$ put
\begin{equation}\label{eq:limit}
 g_j=s^{j-1}X+\sum_{l=1}^{n-2}(M_{n-2})_{lj}\,s^{l}\quad(1\le j\le n-2),\qquad
 g_{n-1}=s^{n-2}X,\qquad g_n=1 ,
\end{equation}
where for $n=1$ only $g_n$ is present.

\begin{proposition}\label{prop:limit}
For each $n\ge1$ there is a constant $c_n$ such that, for every $\mathbb Q[[s]]$-linear $\varphi$,
\[
 L_\varphi\Bigl(\prod_{i<j}(X_i+s_is_j)\Bigr)=c_n\det\bigl([s^{i-1}]\varphi(g_j)\bigr)_{i,j=1}^n .
\]
\end{proposition}

This is the limit $\epsilon\to0$ of Proposition~\ref{prop:nodes}(iii) after division by the Vandermonde
determinant of the nodes. Appendix~\ref{app:limit} shows that (i) and (ii) force $E_T$ to converge to the span of the
columns \eqref{eq:limit}.

\subsection{Orthogonal complements}

\begin{proof}[Proof of Theorem~\ref{thm:alt}]
On the $2n$-dimensional space $V=\mathcal A/s^n\mathcal A$ use the alternating form
\[
 \langle Xp+q,\,Xp'+q'\rangle=[s^{n-1}](pq'-qp'),
\]
which is nondegenerate. For $f\in\mathcal A$ write $\overline f$ for its image under $X\mapsto\overline X=1-4s+s^2-X$. Then
$\langle g,f\rangle=[s^{n-1}](g\overline f-\overline gf)/(X-\overline X)$, so $\langle gh,f\rangle=\langle g,\overline hf\rangle$. Put
$f_j=X^{n-j}(1-s^{2j})$.

\emph{Orthogonality.} We show that $\langle g_i,f_j\rangle=0$ for all $i,j$. For $r=n-j>0$ the quotient
$(X^r-\overline X^r)/(X-\overline X)$ is a palindromic polynomial in $s$ of formal degree $2(r-1)$, since
$s\mapsto1/s$ divides both roots by $s^2$ up to order. Its product with $1-s^{2j}$ is therefore antipalindromic of formal degree
$2(n-1)$ and has no middle coefficient. This gives $\langle1,f_j\rangle=0$, which is clear for $j=n$. For $i<n$ we have $\langle g_i,f_n\rangle=[s^{n-1}]p=0$, where $p$ is the
coefficient of $X$ in $g_i$. For $j<n$ the element $f_j$ is $X$ times the corresponding
column of size $n-1$. The part of $g_i$ free of $X$ is divisible by $s$, so
$\overline Xg_i=s\,(vg_i)$ for an element $vg_i$ of $\mathcal A$, which is computed in \eqref{eq:vg}. Moving $\overline X$ across the form therefore leaves the form of size $n-1$ with $vg_i$,
which lies in the span of the columns \eqref{eq:limit} of size $n-1$ by \eqref{eq:vg} in Appendix~\ref{app:limit}, and
induction applies.

\emph{Proportionality.} The $f_j$ are independent, since for $\varphi=\varphi_0$ their determinant is $\Til(n,0)>0$ (let the $i$th path take $i$ horizontal steps and then one up step). The $g_j$ are independent
too, so the two spans $F$ and $E$ are orthogonal complements. A linear map $\varphi$ has the form $\varphi(g)=\langle g,u\rangle$ in
top degree, for some $u\in V$, and $[s^{i-1}]\varphi(g)=\langle g,s^{n-i}u\rangle$. The span of $u,su,\dots,s^{n-1}u$ is isotropic. If
these elements are linearly dependent, both determinants below vanish. Otherwise their span is Lagrangian. For a
Lagrangian subspace $\Lambda$ with a given basis $(\lambda_i)$, $\det\langle e_j,\lambda_i\rangle$ over a basis $(e_j)$ of $E$ and the same determinant over a basis of
$E^\perp$ are proportional, with a factor that does not depend on $\Lambda$ (Appendix~\ref{app:limit}). Hence, by
Proposition~\ref{prop:limit},
\[
 L_\varphi\Bigl(\prod_{i<j}(X_i+s_is_j)\Bigr)=c'_n\det\bigl([s^{i-1}]\varphi(f_j)\bigr)
\]
with $c'_n$ independent of $\varphi$.

\emph{The constant.} We have $c'_1=1$. Let $n\ge2$ and write $\varphi(g)=h_+g(x^2)+h_-g(t^2)$. Compare the coefficients of
$[s^{n-1}]h_-$. On the left, the slot of degree $n-1$ is evaluated at $s=X=0$, which makes the product vanish
unless it is the last slot. Every other slot gains a factor $X$. On the right only the last column contributes, and each
$f_j$ with $j<n$ is $X$ times the corresponding column of size $n-1$. Both cofactor signs are $+1$. So the two
coefficients are the two sides of the identity of size $n-1$ for the map $g\mapsto\varphi(Xg)$, and $c'_n=c'_{n-1}$ since the right side does not
vanish identically. For $\varphi=\varphi_0$ the shifted map is $\varphi_2$, and the determinant is $\Til(n-1,2)>0$.
\end{proof}

\section{Formal verification}\label{sec:lean}

Every numbered statement except Proposition~\ref{prop:source}, which is cited, is checked in Lean~4 with
Mathlib, using no axioms beyond Lean's three standard ones. In the
\href{https://github.com/6/clank-lab/tree/twenty-vertex-pentagons-v1/results/twenty-vertex-pentagons}{code}, the file
\texttt{Challenge.lean} states them and writes out their definitions. A configuration is given by three arrays of occupied east, south and southeast edges on $n$ columns and
$n+k$ rows, with the boundary values and the vertex condition of the introduction. A family of paths is given by $n$ lists of
steps whose visited lattice points have heights between $0$ and $2n-1+k$ and are pairwise disjoint. All these points have even
coordinate sum, so two paths that cross share one of them. Theorem~\ref{thm:main} is
\begin{quote}\ttfamily\small\frenchspacing
theorem ice\_eq\_tilings (n k : $\mathbb N$) :\\
\hspace*{2em}iceCount n k = tilingCount n k
\end{quote}
A linear map $\varphi$ enters through the sequence $F_m=\varphi(X^m)$, which is an arbitrary sequence of power
series with $F_{m+2}=(1-4s+s^2)F_{m+1}-s^2F_m$, and Theorem~\ref{thm:alt} is
\begin{quote}\ttfamily\small\frenchspacing
theorem alternating (n : $\mathbb N$) (F : $\mathbb N$ $\to$ $\mathbb Q$[[X]])\\
\hspace*{2em}(hF : Rec F) : L n F (kern n) = tileDet n F
\end{quote}
where \texttt{L n F} is the functional \eqref{eq:L}, given on monomials by the same determinant, \texttt{kern n} is
$\prod_{i<j}(X_i+s_is_j)$ and \texttt{tileDet n F} is the determinant on the right. The passage from domino tilings to families of paths, Proposition~\ref{prop:source}, is taken
from \cite{DFG} and is not formalized.

The Lean proofs of Lemma~\ref{lem:ice}, of the independence step in Appendix~\ref{app:nodes} and of the last step of
Theorem~\ref{thm:alt} differ from the ones given here. For Lemma~\ref{lem:ice}, Lean scans a column row by row instead of canceling
marked pairs. It proves independence from the degree bounds alone, without exchanging nodes. In Theorem~\ref{thm:alt}, it proves proportionality by a
continuity argument instead of the complementary minors of Appendix~\ref{app:limit}. Four smaller steps differ too. Lean proves the reflection in
Lemma~\ref{lem:tilings} by induction on the length of the paths. It reads the degree bounds for three and four nodes off the formulas of
Appendix~\ref{app:nodes}. It shows that the inverses $M_d$ exist by a bound in the maximum norm instead of positive definiteness. That the determinants
in Theorem~\ref{thm:alt} do not vanish identically follows there from the columns \eqref{eq:limit} instead of path counts. The versions of these seven steps
printed here are not machine-checked.

\begin{appendices}
\section{Spaces at distinct nodes}\label{app:nodes}

At a node $s$ we have $v+1/v=s+1/s-4$, and multiplication by $v+a$ sends $Xp+q$ to $Xp'+q'$ with
\begin{equation}\label{eq:mult}
 p'=ap-\frac qs,\qquad q'=sp+\Bigl(s+\frac1s-4+a\Bigr)q .
\end{equation}
Let $e_i$ be the elementary symmetric polynomials of $T$ and $\delta=4-e_1$. For $|T|=1$ take $G_T=0$, and for $|T|=2$ take the span of
$X+e_2$. For $|T|=3$ take $p=p_0+p_1s$ and $q=-e_3p_1+q_1s$ with $\delta q_1=p_0+(e_1-e_3)p_1$. For $|T|=4$ take $p=p_0+p_1s+p_2s^2$ and $q=e_4p_2+q_1s+q_2s^2$ with
$\delta q_2=p_1+q_1+e_1p_2$ and
\[
 \delta p_0+(1-4\delta-e_4)q_1+(4-e_3)q_2+\delta(e_4-e_2)(p_2+q_2)=0 .
\]
These systems are solvable because $e_i=O(\epsilon)$. Reducing \eqref{eq:mult} modulo the polynomial of the remaining nodes verifies (i).

\emph{Property} (ii). Let $P_T(u)=\prod_{a\in T}(u-a)$, let $|T|=m\ge3$ and suppose (i) holds. By (i) and induction, $ap-q/s$ has degree at most
$m-3$ on $T\setminus\{a\}$, so
\[
 \sum_{s\in T}\frac{(s-a)(ap(s)-q(s)/s)}{P_T'(s)}=0\qquad\text{for each }a\in T .
\]
This is a polynomial of degree at most $2$ in $a$ with $m\ge3$ zeros. Its outer coefficients give the degree bounds
and its middle coefficient gives the formula for $q(0)$.

\emph{Independence.} The classes of $v$ and $v^2$ modulo $E_T$ are independent when $m\ge2$. The coefficient of $X$ in
$v$ is $-1/s$, which violates the degree bound. If $v^2-cv\in E_T$, the degree bound forces $c=\sum_{s\in T}1/s-4$.
For $m=2$ the constant part of $v^2-cv$ then differs at the two nodes. For $m\ge3$, (i) gives that $v^3+(a-c)v^2$ lies in the
span of $E_{T\setminus\{a\}}$ and $v$. The variables $\alpha_i$ enter symmetrically, so the same holds when $a$ is replaced by a node $a'\notin T$ and
$T\setminus\{a\}$ is kept. The span does not change but $a-c$ does, so $v^2$ lies in
that span, against the induction hypothesis.

\emph{Gluing.} Let $m\ge5$. On $T\setminus\{a\}$ let $W_a=(v+a)^{-1}E_{T\setminus\{a\}}$. Restricting to $T\setminus\{a,b\}$ and multiplying by $(v+a)(v+b)$
turns both $W_a$ and $W_b$ into the span of $E_{T\setminus\{a,b\}}$ and $v$, without loss of dimension. Omitting a third node gives in the same
way the span of $E_{T\setminus\{a,b,c\}}$, $v$ and $v^2$, again without loss of dimension by independence. So an element of $W_a$ extends uniquely to each $W_b$,
the extensions agree with each other, and they form a space $G_T$ of dimension $m-1$ satisfying (i). It does not
contain $1$, because $v+a\notin E_{T\setminus\{a\}}$.

\emph{Property} (iii). Let $B_T$ denote the alternating sum in (iii), and let $d(a,b)=(v+a)(X+ab)$ in $\mathcal A_b$. Normalize a volume element $\omega_T$ of $G_T$ inductively by requiring that
it becomes $\prod_{b\ne a}d(a,b)\;\omega_{T\setminus\{a\}}\wedge1$ when the node $a$ is deleted and the rest is multiplied by $v+a$. For $|T|=2$ take $\omega_T=X+e_2$. For $|T|\ge3$ and each $a$ this holds up to a factor. Deleting both $a$ and $b$ in either order gives the same multiple of
$\omega_{T\setminus\{a,b\}}\wedge1\wedge v$, because $d(a,b)=d(b,a)$. This form is not zero, by independence, and for $|T|=3$ because the coefficient $-1/s$ of $X$ in $v$ keeps $v$ out of $\mathbb K1$ at a single node. So the factor is the same for all $a$ and one rescaling removes it. Then the minor of $\omega_T$ that omits the node $a$ equals
$B_{T\setminus\{a\}}\prod_{b\ne a}(X_b+ab)$. Expansion along the column $1$ sorts the terms of $B_T$ by the node in the last slot.

\section{The limit space and complementary minors}\label{app:limit}

\emph{Positivity.} On the left-justified array with rows of lengths $1,\dots,d$, joining horizontal and vertical neighbors, take
four times the identity minus the adjacency matrix. Its quadratic form is the sum of the squared differences over the edges plus
$\sum_u(4-\deg u)f(u)^2$, so it is positive definite. Eliminating the rows from the shortest to the longest leaves the Schur
complements $4I-J_i-\widehat M_{i-1}$.

\emph{Convergence.} We show by induction on $n=|T|$ that $G_T$ tends to the span of $g_1,\dots,g_{n-1}$. For $n=1$ both are zero, and for $n=2$ the
basis element $X+e_2$ of $G_T$ tends to $X=g_1$. Let $Xp+q$ be a limit, as $\epsilon\to0$, of elements of $G_T$ with bounded coefficients, where $n\ge3$. Bounded means without a pole at $\epsilon=0$, and the limit is the value there. By (ii) we have $q(0)=0$, so $q=sR$.
By (i), and reducing \eqref{eq:mult} modulo the remaining nodes, where the term $q(0)/s$ disappears in the limit, the element
\begin{equation}\label{eq:vg}
 v(Xp+sR)\equiv-XR+sp+(1-4s+s^2)R \pmod{s^{n-1}}
\end{equation}
lies in the limit space of size $n-1$. By induction the part of \eqref{eq:vg} free of $X$ is, up to a constant, $-\widehat M_{n-3}$ applied to
the coefficients of $R$, so
$(4I-J_{n-2}-\widehat M_{n-3})R$ is the vector of the first $n-2$ coefficients of $p$. Thus the limit lies in the span of $g_1,\dots,g_{n-1}$. Both spaces have
dimension $n-1$, so they are equal. Hence $G_T$ has a basis with bounded coefficients that
converges to $g_1,\dots,g_{n-1}$. Extend it by $g_n=1$. Over $\mathbb K$, its determinant and the right side of (iii), both divided by the
Vandermonde determinant of the nodes, are proportional by a scalar in $\mathbb K$ that does not depend on $\varphi$. For the map with $\varphi(X)=1$ and
$\varphi(1)=s^{n-1}$ we have $\det([s^{i-1}]\varphi(g_j))=1$, so this scalar has no pole at $\epsilon=0$ and its value there is a rational number $c_n$. This proves
Proposition~\ref{prop:limit}.

\emph{Complementary minors.} Measure volumes in $V$ by $\frac1{n!}$ times the $n$th exterior power of the form. Let $\Lambda$ be a Lagrangian subspace with basis
$(\lambda_i)$ and let $E\subset V$ have dimension $n$ and basis $(e_j)$. The form identifies $V/E^\perp$ with the dual of $E$, so
$\det\langle e_j,\lambda_i\rangle$ is the volume of $E^\perp\oplus\Lambda$ times a factor that depends only on the bases of $E$ and $E^\perp$. It also
identifies $V/\Lambda$ with the dual of $\Lambda$, so the same determinant is, up to the universal sign $(-1)^{\binom n2}$, the volume of $E\oplus\Lambda$. The first statement for
$E$ and the second for $E^\perp$ show that the determinants for $E$ and $E^\perp$ are proportional, with a factor independent of $\Lambda$.

\end{appendices}


\begin{thebibliography}{9}

\bibitem{BC}
S. H. Byun and M. Ciucu,
\href{https://doi.org/10.1090/proc/17718}{A short combinatorial proof of Di Francesco's conjecture on Aztec triangles},
\emph{Proc. Amer. Math. Soc.}, published online June 12, 2026.

\bibitem{CHK}
S. Corteel, F. Huang and C. Krattenthaler,
\href{https://arxiv.org/abs/2305.01774}{Domino tilings of generalized Aztec triangles},
arXiv:2305.01774, 2023.

\bibitem{DF}
P. Di Francesco,
\href{https://doi.org/10.37236/10227}{Twenty vertex model and domino tilings of the Aztec triangle},
\emph{Electron. J. Combin.} \textbf{28}(4) (2021), P4.38.

\bibitem{DFO}
P. Di Francesco,
Triangular ice: combinatorics and limit shapes (joint work with B. Debin and E. Guitter), in
\href{https://doi.org/10.4171/OWR/2022/57}{Enumerative Combinatorics},
\emph{Oberwolfach Rep.} \textbf{19} (2022), 3239--3242.

\bibitem{DFG}
P. Di Francesco and E. Guitter,
\href{https://doi.org/10.37236/8809}{Twenty-vertex model with domain wall boundaries and domino tilings},
\emph{Electron. J. Combin.} \textbf{27}(2) (2020), P2.13.

\bibitem{KKS}
C. Koutschan, C. Krattenthaler and M. J. Schlosser,
\href{https://doi.org/10.1016/j.jsc.2024.102352}{Determinant evaluations inspired by Di Francesco's determinant for twenty-vertex configurations},
\emph{J. Symbolic Comput.} \textbf{127} (2025), 102352.

\end{thebibliography}
\end{document}